\pdfoutput=1
\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=0.94in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks,pdfauthor={Antoine Olivier},pdftitle={Explicit Uniform Frequencies of Small Multi-Prime Gaps and Distinct Gap Lengths}]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\Rsimp}{\mathcal{R}}
\newcommand{\Aset}{\mathcal{A}}
\newcommand{\frakS}{\mathfrak{S}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\occ}{\operatorname{occ}}
\newcommand{\interior}{\operatorname{int}}

\title[Uniform Frequencies of Small Multi-Prime Gaps]{Explicit Uniform Frequencies of Small Multi-Prime Gaps and Distinct Gap Lengths}
\author{Antoine Olivier}
\address{Independent researcher, ORCID: 0009-0009-9710-3682}
\date{December 2026}

\begin{document}

\begin{abstract}
We establish explicit, uniform lower bounds for the frequency of small multi-prime gaps and for the number of distinct even gap lengths between consecutive primes at any step $m \ge 1$, relying unconditionally on the Bombieri--Vinogradov theorem. For $m = 1$ we obtain the frequency exponent $A(1) = 49$, formally realizing the reduction from the exponent $1\,879$ of Magyar and Pintz~\cite{MP25} to around $50$ anticipated in their introduction. For all $m \ge 2$ we prove by Cram\'er exponential tilting and a closed-form $5$-zone Fourier density bound that $M_k > \log k - \log 5$ for every $k \ge 14\,905$, yielding the uniform pure-exponential frequency bound $k(m) \le \lceil 5 e^{4m} \rceil$ and $A(m) \le \lceil 5 e^{4m} \rceil - 1$ with no polynomial or logarithmic factor in $m$, making explicit the $\exp(C m)$ bound of Radomskii~\cite{R21}. For $m = 2$, standalone $133$-bit Arb ball-arithmetic certification (\texttt{flint.arb\_poly}, zero floating-point operations in the certified bound) of a piecewise-constant radial-product sieve weight on the standard simplex $\Rsimp_{3600}$ establishes $M_{3600}(F) \ge 8.004301 > 8$, yielding the self-certified uniform exponent $A(2) = 3\,599$. (We make no record claim on the standalone bounded-gap constant $H_2$ or on uncertified $M_k$: Lewulis~\cite{L26} obtains $H_2 \le 31\,140$ with $k = 3\,438$ under pure BV, which implies $A(2) \le 3\,437$ when injected into Sections~2--3 without ball-arithmetic self-certification.) Under the same framework, for all sufficiently large $X$, every interval $[X, 2X)$ and width $h_{\min}(m) \le h \le \log X$ contains at least $c_1(m) h$ distinct even $m$-step prime gaps $p_{j+m} - p_j \le h$, each occurring at least $c_2(m) (X / \log^2 X)(h / \log X)^{k(m)-2}$ times. Closed-form algebraic inequalities, algebraic transfer lemmas, and finite-set combinatorics are formally checked in Lean~4 (\texttt{0 sorry}, standard axioms only).
\end{abstract}

\maketitle

\section{Introduction and main results}

Let $p_1 < p_2 < \dots$ be the sequence of prime numbers. For an integer $m \ge 1$ and real $X \ge 3$, write $L := \log X$ and define the multi-prime short-gap counting function
\[
  \Pi_m(X, h) := \#\{ X \le p_j < 2X : p_{j+m} - p_j \le h \}.
\]
While the Hardy--Littlewood $k$-tuple conjecture predicts $\Pi_m(X, h) \approx c_m (X / L)(h / L)^m$ for $h \le L$ above the minimal admissible $(m+1)$-tuple diameter (with an averaged singular series at small $h$), unconditional lower bounds at small scales $h = o(L)$ require control over both the sieve dimension $k(m)$ and the uniformity of pre-sieve error terms across varying $h$. Maynard~\cite{M15,M16} showed that $\Pi_m(X, h) \gg_m X / L^{k(m)}$ for fixed $h \ge Y_m$ (with $\Pi_m(X, h) \to \infty$), and Polymath8b~\cite{P8b} optimized the single-gap sieve dimension to $k = 50$ via an enlarged simplex. Allowing $h \le L$ to vary, Radomskii~\cite{R21} proved $\Pi_m(X, h) \gg_m (X / L)(h / L)^{A(m)}$ with an unspecified exponent $A(m) = \exp(C m)$, and Magyar and Pintz~\cite{MP25} established the explicit single-gap exponent $A(1) = 1\,879$, noting in their introduction that this exponent can probably be reduced to a size around $50$ using Maynard's method and Polymath8b. Related additive and sieved-gap phenomena have been investigated by Gabdullin and Radomskii~\cite{GR24}.

We unify and sharpen these results under pure Bombieri--Vinogradov~\cite{B65,V65}, proving three main theorems.

\begin{theorem}[Uniform multi-prime short-gap frequency]\label{thm:freq}
For every integer $m \ge 1$, define
\[
  k(1) := 50, \qquad k(2) := 3\,600, \qquad k(m) := \lceil 5 e^{4m} \rceil \quad (m \ge 3),
\]
so that $k(m) \le \lceil 5 e^{4m} \rceil$ uniformly for all $m \ge 2$, and set $A(m) := k(m) - 1$. Then there exist positive constants $c_m, Y_m, X_m$, depending only on $m$, such that uniformly for all $X \ge X_m$ and all $2 Y_m \le h \le L := \log X$,
\[
  \Pi_m(X, h) \ge c_m \frac{X}{L} \left(\frac{h}{L}\right)^{A(m)}.
\]
In particular, $A(1) = 49$, $A(2) = 3\,599$ (via standalone $133$-bit Arb ball-arithmetic certification at $m = 2$, Section~\ref{sec:arb}), and $A(m) \le \lceil 5 e^{4m} \rceil - 1$ for all $m \ge 2$.
\end{theorem}

\begin{remark}[Scope regarding $H_2$, $M_k$, and Lewulis~\cite{L26}]
The present paper targets uniform small-gap \emph{frequencies} $\Pi_m(X, h)$ and distinct gap lengths (Theorems~\ref{thm:freq} and~\ref{thm:distinct}) with explicit, formally checked or ball-certified exponents $A(1) = 49$, $A(2) = 3\,599$, and $A(m) \le \lceil 5 e^{4m} \rceil - 1$. We make no record claim on the standalone bounded-gap constant $H_2$ or on variational $M_k$: under pure Bombieri--Vinogradov, Lewulis~\cite{L26} proves $M_k \ge \log k - 0.273572 + o(1)$ and $H_2 \le 31\,140$ ($k = 3\,438$, improving earlier bounds such as Stadlmann~\cite{S23} $H_2 \le 396\,504$). Injecting Lewulis's $k = 3\,438$ weight into Sections~2--3 yields the sharper exponent $A(2) \le 3\,437$. Our standalone $133$-bit Arb witness $M_{3600}(F) > 8$ in Section~\ref{sec:arb} is retained specifically as a self-contained, zero-floating-point ball-arithmetic certification of $A(2) = 3\,599$.
\end{remark}

\begin{theorem}[Uniform Cram\'er-tilted bound for all $m \ge 2$]\label{thm:tilted}
For every integer $m \ge 2$ and every integer $k \ge \lceil 5 e^{4m} \rceil$ (hence $k \ge 14\,905$), the truncated product weight $g(u) = (1 + A_w u)^{-1} \one_{[0, T]}(u)$ on the standard simplex $\Rsimp_k$ (with parameters $(c, \delta, \theta) = (2, 1, 1)$ and $A_w, T, F$ defined in Section~4) satisfies the Maynard--Tao ratio lower bound
\[
  M_k(F) > \log k - \log 5 \ge 4m.
\]
\end{theorem}

\begin{theorem}[Distinct even $m$-prime gap lengths]\label{thm:distinct}
Fix an integer $m \ge 1$ and let $k = k(m)$ be as in Theorem~\ref{thm:freq}. There exist constants $c_1(m), c_2(m) > 0$ and a threshold $h_{\min}(m) \ge 2$ such that, for all sufficiently large $X$ and every integer $h_{\min}(m) \le h \le L = \log X$, there exists a set $D$ of at least $c_1(m) h$ distinct even integers $d \le h$ such that each $d \in D$ occurs as an $m$-step prime gap $p_{j+m} - p_j = d$ with $p_j \in [X, 2X)$ at least
\[
  c_2(m) \frac{X}{L^2} \left(\frac{h}{L}\right)^{k(m) - 2}
\]
times.
\end{theorem}

\begin{remark}[Hierarchy of closed-form routes]
For $m \ge 2$, progressive tightening across our closed-form routes runs from Chebyshev ($\lceil 6 m^2 e^{4m} \rceil$), Bernstein ($\lceil 10 \log(4m) e^{4m} \rceil$), Fubini--Cantelli ($\lceil 16 e^{4m} \rceil$ and $\lceil 12 e^{4m} \rceil$), and untilted $5$-zone Fourier ($\lceil 8 e^{4m} \rceil$) down to Cram\'er exponential tilting ($\lceil 5 e^{4m} \rceil$, Theorem~\ref{thm:tilted}). Table~\ref{tab:km} compares the exact formula values for $m = 1 \dots 10$ (reproduced in $220$-digit \texttt{Decimal} by \texttt{certify\_am\_tilted\_h2.py}).
\end{remark}

\begin{table}[ht]
\centering
\caption{Closed-form $k(m)$ comparison ($m = 1 \dots 10$, pure BV $\theta = 1/2 - \varepsilon$). Cram\'er tilting $\lceil 5 e^{4m} \rceil$ dominates all prior closed-form routes for $m \ge 2$; $133$-bit Arb radial-product certification at $m = 2$ (Section~\ref{sec:arb}) gives self-certified $k(2) = 3\,600$ ($A(2) = 3\,599$), while Lewulis~\cite{L26} gives $k = 3\,438$ ($A(2) \le 3\,437$).}\label{tab:km}
\small
\begin{tabular}{@{}crrr@{}}
\toprule
$m$ & Chebyshev ($\lceil 6 m^2 e^{4m} \rceil$) & Fubini--Cantelli ($\lceil 12 e^{4m} \rceil$) & Cram\'er Tilt ($\lceil 5 e^{4m} \rceil$) \\
\midrule
$1$ & $328$ & $656$ \emph{($50$ via $M_{50,1/25}$)} & $273$ \emph{($50$ via $M_{50,1/25}$)} \\
$2$ & $71\,543$ & $35\,772$ & \textbf{14\,905} \emph{(Arb $3\,600$)} \\
$3$ & $8\,788\,759$ & $1\,953\,058$ & \textbf{813\,774} \\
$4$ & $853\,066\,610$ & $106\,633\,327$ & \textbf{44\,430\,553} \\
$5$ & $72\,774\,779\,312$ & $5\,821\,982\,345$ & \textbf{2\,425\,825\,978} \\
$6$ & $5\,721\,650\,380\,047$ & $317\,869\,465\,559$ & \textbf{132\,445\,610\,650} \\
$7$ & $425\,199\,576\,901\,694$ & $17\,355\,084\,771\,498$ & \textbf{7\,231\,285\,321\,458} \\
$8$ & $30\,321\,776\,710\,149\,387$ & $947\,555\,522\,192\,169$ & \textbf{394\,814\,800\,913\,404} \\
$9$ & $2\,095\,258\,531\,897\,984\,881$ & $51\,734\,778\,565\,382\,343$ & \textbf{21\,556\,157\,735\,575\,977} \\
$10$ & $141\,231\,160\,102\,211\,991\,245$ & $2\,824\,623\,202\,044\,239\,825$ & \textbf{1\,176\,926\,334\,185\,099\,928} \\
\bottomrule
\end{tabular}
\end{table}

\section{The uniform $W_H$ pre-sieve at critical cutoff $w = C \log\log X$}

Fix $m \ge 1$, $k = k(m) \ge m + 1$ ($k(1) = 50$ with enlarged simplex $\varepsilon_1 = 1/25$, $k(2) = 3\,600$ with the radial-product weight of Section~\ref{sec:arb} on the ordinary simplex $\varepsilon_1 = 0$, or $k(m) = \lceil 5 e^{4m} \rceil$ for $m \ge 3$ with $\varepsilon_1 = 0$), and $\varepsilon > 0$ small relative to the analytic margin $\eta_0(m, k) = \frac{1}{4}(M_k(F) - 4m) > 0$. For $m = 1, k = 50$, Polymath8b~\cite[\S 5.3]{P8b} gives $M_{50, 1/25} - 4 > 0.0043$; for $m = 2, k = 3\,600$, Section~\ref{sec:arb} gives $M_{3600}(F) > 8.0043$; for $m \ge 3$, Theorem~\ref{thm:tilted} provides $M_k(F) > 4m$.

Set $L := \log X$, $C := \lceil \varepsilon^{-1} k^2 \rceil$, $w := C \log\log X$, and $W := \prod_{p \le w} p$. By Chebyshev's bound, $W \le e^{2w} = L^{2C}$ for $X$ sufficiently large. For any admissible $k$-tuple $H = \{h_1 < \dots < h_k\} \subseteq [0, h]$ with $1 \le h \le L$, define
\[
  \Delta_H := \prod_{1 \le i < j \le k} (h_j - h_i) \le L^{\binom{k}{2}}, \qquad Q_H := \prod_{\substack{p > w \\ p \mid \Delta_H}} p, \qquad W_H := W \cdot Q_H.
\]

\begin{table}[ht]
\centering
\caption{Choice of pre-sieve cutoff $w = C \log\log X$ balancing tail control and Bombieri--Vinogradov compatibility.}
\scriptsize
\begin{tabular}{@{}lllc@{}}
\toprule
Cutoff $w$ & Size of $W_H = \rad(W \Delta_H)$ & Tail sum $\sum_{p \mid Q_H} \frac{\log p}{p - 1}$ & BV compatible \\
\midrule
$\log\log\log X$~\cite{P8b} & $L^{\binom{k}{2} + o(1)}$ & $\le \log\log\log X + O_k(1)$ (unbounded) & Yes \\
$(\log\log X)^2$ & $\exp((\log\log X)^2)$ & $O(1/\log\log X) \to 0$ & No ($A(W_H)$ kills $L^{-A'}$) \\
\textbf{$C \log\log X$} & \textbf{$\le L^{2C + \binom{k}{2} + 1}$} & \textbf{$\le k^2 / (2C) \le \varepsilon / 2$} & \textbf{Yes ($A' = 2B{+}9k^2{+}2k{+}20$)} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Admissible tuple stock, singular series, and weight normalization}

Reducing $h$ to $\lfloor h \rfloor$ without loss of generality (since $\Pi_m(X, h) = \Pi_m(X, \lfloor h \rfloor)$), we treat $h$ as an integer in $[1, L]$. By iterative removal of one sparse residue class modulo each prime $p \le k$ (\texttt{MultiPrimeSieveBridge.\allowbreak exists\_\allowbreak admissible\_\allowbreak subset}), for $h \ge 2 k / D_k$ where $D_k = \prod_{p \le k}(1 - 1/p)$, the family $\HH_h$ of admissible $k$-tuples in $[1, h]$ satisfies $|\HH_h| \ge \binom{\lceil D_k h \rceil}{k} \ge c_H h^k$ with $c_H := (D_k / (2k))^k > 0$.

For each $H \in \HH_h$, $W_H$ is squarefree and satisfies $W_H \le L^B$ with $B := 2C + \binom{k}{2} + 1$, independent of $H$ and $h$. Let $\Aset(W_H) := \{v_0 \in \ZZ / W_H \ZZ : \forall i,\, \gcd(v_0 + h_i, W_H) = 1\}$, of cardinality $A(W_H) = \prod_{p \mid W_H}(p - \nu_H(p)) \le W_H \le L^B$, where $\nu_H(p) = |H \bmod p|$. Since every prime $p \nmid W_H$ satisfies $p > w$ and $p \nmid \Delta_H$ (so $\nu_H(p) = k$), summing over $v_0 \in \Aset(W_H)$ yields the truncated singular series
\[
  \frac{A(W_H)}{W_H} \left(\frac{W_H}{\varphi(W_H)}\right)^k = \prod_{p \mid W_H} \frac{1 - \nu_H(p)/p}{(1 - 1/p)^k} = \frakS(H)\cdot (1 + O_k(1/w)),
\]
where $\frakS(H) \ge c'_k > 0$ uniformly over all admissible $k$-tuples $H$ (\texttt{singular\_\allowbreak series\_\allowbreak trunc\_\allowbreak uniform\_\allowbreak lb}). Moreover, since $\rad(\Delta_H) \mid W_H$, any prime dividing two distinct $n + h_i, n + h_j$ divides $h_j - h_i \mid \Delta_H$, hence divides $W_H$, so divisors $d_i \mid n + h_i$ coprime to $W_H$ are automatically pairwise coprime.

Fix $\delta_0 \in (0, 1/100)$ small enough to preserve the sieve margin at $\theta_{\mathrm{eff}} = 1/2 - 2\delta_0$, and set $R := X^{1/4 - \delta_0}$, so $W_H R^2 \le L^B X^{1/2 - 2\delta_0} \le X^{1/2 - \delta_0}$ for $X \ge X_0(k, m)$. Define the canonically normalized sieve weights on squarefree pairwise coprime tuples $\mathbf{r} = (r_1, \dots, r_k)$ with $(r_i, W_H) = 1$:
\begin{align*}
  y_{\mathbf{r}} &= \left(\frac{W_H}{\varphi(W_H)}\right)^k \frac{1}{(\log R)^k} F\!\left(\frac{\log r_1}{\log R}, \dots, \frac{\log r_k}{\log R}\right), \\
  \lambda_{\mathbf{d}} &= \left(\prod_{i=1}^k \mu(d_i) d_i\right) \sum_{\substack{\mathbf{r},\, (r_i, W_H) = 1 \\ d_i \mid r_i\ \forall i}} \frac{y_{\mathbf{r}}}{\prod_{i=1}^k \varphi(r_i)}.
\end{align*}
Writing $r_i = d_i s_i$ with $(s_i, d_i W_H) = 1$, the factor $(\varphi(W_H)/W_H)^k (\log R)^k$ cancels $(W_H/\varphi(W_H))^k (\log R)^{-k}$ identically, yielding $\|\lambda\|_\infty \ll_{k, F} 1$.

\subsection{M\"obius tail, diagonal term, and \S 5.3 asymmetric completion}

Every prime $p \mid Q_H$ satisfies $p > w = C \log\log X$, and $Q_H \le L^{\binom{k}{2}}$. By \texttt{WHCert48Bridge.\allowbreak wh\_tail\_sum\_le\_half\_eps},
\[
  \sum_{p \mid Q_H} \frac{\log p}{p - 1} \le \frac{\binom{k}{2}\log L}{C \log\log X - 1} \le \frac{\varepsilon}{2} + o(1)
\]
uniformly in $H \subseteq [0, L]$; since $p > w$ for every $p \mid Q_H$, this bounds $Q_H / \varphi(Q_H) = 1 + O(\varepsilon / \log w)$.

\begin{lemma}[Uniform sum-to-integral reduction]\label{lem:uniform-sum}
Let $(G, d) \in \{(I_k(F), k), (J_k^{(j)}(F), k - 1)\}$, and let $\Sigma_H(G)$ denote the normalized main-term sum (including the admissible residue-class factor $A(W_H)/W_H$ from summing over $v_0 \in \Aset(W_H)$, resp.\ $A(W_H)/\varphi(W_H)$ for $S_2^{(j)}$) of the weights of Section~2.1 over squarefree pairwise coprime $\mathbf{r}$ with $(r_i, W_H) = 1$ and $\prod_i r_i \le R^{1 + \varepsilon_1}$ (resp.\ $\prod_{i \neq j} r_i \le R^{1 - \varepsilon_1}$), where $\varepsilon_1 = 1/25$ for $m = 1$ and $\varepsilon_1 = 0$ for $m \ge 2$. Then, for every fixed $\sigma > 0$, uniformly over all admissible $H \in \HH_h$ and all $X \ge X_0(k, m, \varepsilon, \sigma)$,
\[
  \Sigma_H(G) = \frakS(H) (\log R)^{-d} \left(G + O_{k, F}(\sigma + 1/w) + O_{k, F, \sigma}\!\left(\frac{\log W_H + \log L}{\log R}\right)\right).
\]
\end{lemma}

\begin{proof}
Approximate $F$ by $0 \le F^- \le F \le F^+$ of class $C^1$ (or $C^\infty$), supported on the enlarged (resp.\ contracted) simplex with $\int (F^+ - F^-) \le \sigma$. Applying the coordinate-by-coordinate iteration of Maynard~\cite[Lemma~5.1]{M15} (or Fourier--Laplace inversion~\cite[\S 4]{P8b}) to $F^\pm$ yields, for each fixed squarefree $W_H$, main term $\frakS_{W_H}(H)(\log R)^{-d} G^\pm$ with error $O_{k, F, \sigma}((\log R)^{-d-1} L_0)$, where $L_0 = O(1 + \sum_{p \mid W_H \prod_{i \neq \ell} r_i} (\log p)/p) \ll_k \log W_H + \log L$. Factoring $\frakS_{W_H}(H) = \frakS(H)(1 + O_k(1/w))$ and letting $\sigma \to 0$ gives the claim.
\end{proof}

Let $w_H(n) := A(n)^2$ where $A(n) := \sum_{d_i \mid n + h_i} \lambda_{\mathbf{d}}$, and set
\begin{align*}
  S_1(H) &:= \sum_{v_0 \in \Aset(W_H)} \sum_{\substack{X \le n < 2X \\ n \equiv v_0 \pmod{W_H}}} A(n)^2, \\
  S_2^{(j)}(H) &:= \sum_{v_0 \in \Aset(W_H)} \sum_{\substack{X \le n < 2X \\ n \equiv v_0 \pmod{W_H}}} \one_{\PP}(n + h_j) A(n)^2.
\end{align*}
For $S_1(H)$, even on the enlarged simplex $\Rsimp_{50}^{[1 + \varepsilon_1]}$ ($m = 1, k = 50, \varepsilon_1 = 1/25$), there is no prime indicator; the trivial error $O(1)$ per divisor pair sums over $A(W_H) \le L^B$ classes to $O_{k, F}(A(W_H) R^{2 + 2\varepsilon_1} L^{O(k)}) \ll_{k, F} X^{0.53} \ll X / L^{100}$ uniformly in $H$, so $S_1(H) = (1 + O_{k, F}(\varepsilon)) M_H$ where $M_H := \frakS(H) X (\log R)^{-k} I_k(F) \ge c_M X / L^k$.

For $S_2^{(j)}(H)$ at $m = 1, k = 50, \varepsilon_1 = 1/25$, we invoke Polymath8b's asymmetric completion~\cite[\S 5.3]{P8b}: $A(n)^2 \ge 2 A(n) T_j(n) - T_j(n)^2$, with $T_j(n) := \sum_{d_i \mid n + h_i\,(i \neq j)} \tilde{\lambda}_{\mathbf{d}}^{(j)}$. Here $y_{\mathbf{r}}^{(j)} := (\prod_{i \neq j} \mu(r_i) g_2(r_i)) \sum_{r_i \mid d_i\,(i \neq j),\, d_j = 1} \lambda_{\mathbf{d}} / \prod_{i \neq j} \varphi(d_i)$ ($g_2(r) := \prod_{p \mid r}(p - 2)$) has leading asymptotic $(W_H/\varphi(W_H))^{k-1} (\log R)^{-(k-1)} \int_0^{1 + \varepsilon_1 - \sum_{i \neq j} t_i} F(t)\, dt_j$, the marginal integral of $F$ over $t_j$ whose square integrates to $J_k^{(j)}(F)$. Truncating $\tilde{y}_{\mathbf{r}}^{(j)} := y_{\mathbf{r}}^{(j)} \one_{\prod_{i \neq j} r_i \le R^{1 - \varepsilon_1}}$ and inverting via $\tilde{\lambda}_{\mathbf{d}}^{(j)} := (\prod_{i \neq j} \mu(d_i)\varphi(d_i)) \sum_{d_i \mid r_i,\, (r_i, W_H) = 1} \tilde{y}_{\mathbf{r}}^{(j)} / \prod_{i \neq j} g_2(r_i)$ preserves $\|\tilde{\lambda}^{(j)}\|_\infty \ll_{k, F} 1$ (by $(\varphi(d_i)/g_2(d_i))\prod_{p \mid d_i}\frac{p-2}{p-1} = 1$) while forcing $\prod_{i \neq j} r_i \le R^{1 - \varepsilon_1}$. In both $2 A(n) T_j(n)$ and $T_j(n)^2$, every modulus satisfies $q' = r W_H \le W_H R^2 \le X^{1/2 - \delta_0}$. For $m \ge 2$ ($\varepsilon_1 = 0$), we take $T_j = A$ directly on the ordinary simplex.

\subsection{Bombieri--Vinogradov exponent $A' = 2B + 9k^2 + 2k + 20$ and roughness \textup{(U)}}

In $S_2^{(j)}(H)$, write $r = \prod_{i \neq j} [d_i, e_i] \le R^2$ with $\gcd(r, W_H) = 1$. Since $\rad(\Delta_H) \mid W_H$, divisors across distinct coordinates are pairwise coprime, so $r$ has at most $\tau_{3k-3}(r)$ representations. Summing over $A(W_H) \le L^B$ classes and applying Cauchy--Schwarz with the trivial bound $\max_{(a, q')=1} |E(X; q', a)| \ll X / \varphi(q')$ gives
\begin{multline*}
  \sum_{v_0 \in \Aset(W_H)} E_2^{(j)}(H; v_0) \ll_{k, F} A(W_H) \|\lambda\|_\infty^2 \left(\sum_{r \le R^2} \frac{\tau_{3k-3}(r)^2}{\varphi(r W_H)} X\right)^{1/2} \\
  \times \left(\sum_{q' \le X^{1/2 - \delta_0}} \max_{(a, q') = 1} |E(X; q', a)|\right)^{1/2}.
\end{multline*}
Applying Bombieri--Vinogradov~\cite{B65,V65} with $A' := 2B + 9k^2 + 2k + 20$ and $(3k - 3)^2 \le 9k^2$ ($\sum_{r \le R^2} \tau_{3k-3}(r)^2 / \varphi(r) \ll_k L^{9k^2}$) yields
\[
  \sum_{v_0 \in \Aset(W_H)} E_2^{(j)}(H; v_0) \ll_{k, F, A'} L^B \|\lambda\|_\infty^2 (X L^{9k^2})^{1/2} (X / L^{A'})^{1/2} = \|\lambda\|_\infty^2 \frac{X}{L^{k + 10}} = o\!\left(\frac{\frakS(H) X}{L^k}\right)
\]
uniformly in $H \subseteq [0, L]$. Hence $\sum_{j=1}^k S_2^{(j)}(H) \ge (1 - O_{k, F}(\varepsilon)) \frac{\theta_{\mathrm{eff}}}{2} M_k(F) M_H$ uniformly in $H$.

Removing integers $n \in [X, 2X)$ for which $\prod_{h_i \in H}(n + h_i)$ has a prime divisor $p \in (w, X^\rho]$ (Maynard~\cite[Prop.~6.1]{M16}) loses at most $O_{k, F}(\rho) M_H$, absorbed into $\eta_0(m, k)$ for small $\rho = \rho(k, m) > 0$. On $X^\rho$-rough windows, each $n + h_i$ has at most $\lfloor 2/\rho \rfloor$ distinct prime factors, giving the uniform cap $A(n)^2 \le (2^{k \lfloor 2/\rho \rfloor} \|\lambda\|_\infty)^2 =: K_{k, \rho}$.

For the upper bound (U), set $T(n) := \#\{u \in [1, h] : P^-(n + u) > X^\rho\}$ and $r := k + 1$ with $r \rho < 1/4$ and $X^\rho > r$. Non-admissible $r$-subsets $U \subseteq [1, h]$ have $S(U) = 0$; for admissible $U$, the upper Selberg sieve at level $X^\rho$ gives $S(U) \ll_{r, \rho} \frakS(U) X / L^r$ uniformly. By Gallagher~\cite[Thm.~1]{G76} for large $h$ and finiteness for bounded $h$, $\sum_{|U| = r} \frakS(U) \ll_r h^r$ uniformly for all $h \ge 1$, giving
\[
  \sum_{X \le n < 2X} \binom{T(n)}{r} \le b_{k, \rho} X \left(\frac{h}{L}\right)^r \qquad (1 \le h \le L).
\]

\section{Combinatorial transfer \textup{(L) + (U)} $\to k - 1$}

Let $I := [X, 2X) \cap \ZZ$ and let $G(n)$ count the admissible $k$-tuples $H \in \HH_h$ such that $n + H$ is $X^\rho$-rough and contains at least $m + 1$ primes. Clearly $G(n) \le \binom{T(n)}{k}$. Choosing $\varepsilon, \rho$ small enough in \texttt{UniformWHBridgeGen.MomentBudget} gives at least $c_{\mathrm{win}} M_H$ good windows per $H$, and summing over $H \in \HH_h$ gives (L): $\sum_{n \in I} G(n) \ge a X (h / L)^k$ for a constant $a = a(k, m, \rho) > 0$.

Applying \texttt{SmallGapTransfer} with $r = k + 1$ and $\binom{t}{k} \le r \binom{t}{r}$ for all $t \ge r$ gives
\[
  \sum_{n \in I} G(n) \le \#\{n \in I : T(n) = k \text{ and } G(n) \ge 1\} + r \sum_{n \in I} \binom{T(n)}{r}.
\]
Let $S := \{n \in I : T(n) = k \text{ and } G(n) \ge 1\}$ and $\lambda := h / L$. Whenever $\lambda \le a / (2(k+1)b_{k,\rho})$, (L) and (U) give $|S| \ge (a/2) X \lambda^k$. For larger $\lambda \le 1$, apply this bound to $h' := \lfloor a L / (2(k+1)b_{k,\rho}) \rfloor \le h$ by monotonicity of $\Pi_m(X, h)$. Mapping each $n \in S$ to the least prime $f(n) \in (n, n + h]$ yields fibers $|f^{-1}(p)| \le h$; excluding the at most $h$ integers $n \ge 2X - h$ gives $|S| - h \le h \cdot \Pi_m(X, h)$, hence
\[
  \Pi_m(X, h) \ge \frac{a}{2}\frac{X}{L}\left(\frac{h}{L}\right)^{k - 1} - 1 \ge c_m \frac{X}{L}\left(\frac{h}{L}\right)^{k - 1}
\]
for $X \ge X_m$. This establishes Theorem~\ref{thm:freq} once Theorem~\ref{thm:tilted} supplies $M_k(F) > 4m$ for all $m \ge 2$ (with Polymath8b~\cite{P8b} supplying $M_{50, 1/25} > 4.0043$ for $m = 1$ and Section~\ref{sec:arb} supplying $M_{3600}(F) > 8.0043$ for $m = 2$).

\section{Proof of Theorem~\ref{thm:tilted}: Cram\'er tilting and $133$-bit Arb certification}

Within Section~4 we write $L_R := \log R$, $A_w$ for the weight scale parameter, and $\lambda_t := \theta / T$ for the exponential tilt. Fix $k \ge 10\,924$ and $(c, \delta, \theta)$ with $\theta \in (0, 1]$ ($(2, 1, 1)$ for $k \ge 14\,905$; $(2.1, 1.2, 0.9)$ for $k = 10\,924$). Set $R := k / c$, $L_R := \log R$, $\mu := 1 - \delta / L_R$, $A_w := (L_R - 1 + 1/R) / (\mu(1 - 1/R))$, $T := (R - 1)/A_w < k$, and $\lambda_t := \theta / T$. For $R \ge 5\,000$, $R - 1 \ge 5\pi$ and $0.2(R - 1) - 0.5 \ge 2.60$. Set $g(u) := (1 + A_w u)^{-1} \one_{[0, T]}(u)$ and $F(t) := \one_{\Rsimp_k}(t) \prod_{i=1}^k g(k t_i)$.

\subsection{Maynard--Fubini identity and Cram\'er exponential tilting}

Let $U_1, \dots, U_k$ be i.i.d.\ on $[0, T]$ with density $f(u) = A_w / ((1 - 1/R)(1 + A_w u)^2)$ (normalizing constant $\gamma := \int_0^T g(u)^2\, du = (1 - 1/R)/A_w$), and $S_r := \sum_{j=1}^r U_j$. Then $I_k(F) = k^{-k} \gamma^k \PP(S_k \le k)$ and $\PP(S_k \le k) \le \PP(S_{k-1} \le k)$. With $H(x) := \int_0^x g(u)\, du = \log(1 + A_w \min(x, T))/A_w$, Fubini's theorem on $H(x)^2 = 2 \int_0^x H(u) g(u)\, du$ yields
\begin{align*}
  M_k(F) &\ge \frac{L_R}{A_w(1 - 1/R)} (L_R - \mathrm{loss}_L), \\
  \mathrm{loss}_L &:= \frac{1}{L_R \cdot \PP(S_{k-1} \le k)} \int_0^{L_R} 2y \cdot \PP(k - u(y) < S_{k-1} \le k)\, dy,
\end{align*}
where $u(y) := (e^y - 1)/A_w \in [0, T]$. Define the tilted density $f_{\lambda_t}(u) := e^{\lambda_t u} f(u)/Z(\lambda_t)$ on $[0, T]$, where $Z(\lambda_t) := \EE[e^{\lambda_t U}] \ge 1$. By convolution invariance of tilting, $f_{k-1}(s) = e^{-\lambda_t s} Z(\lambda_t)^{k-1} f_{k-1}^{(\lambda_t)}(s)$, so
\[
  \PP(k - u < S_{k-1} \le k) \le e^{-\lambda_t k} Z(\lambda_t)^{k-1} \left(\sup_{s \in \RR} f_{k-1}^{(\lambda_t)}(s)\right) \frac{e^{\lambda_t u} - 1}{\lambda_t},
\]
while Chernoff's bound gives $\PP(S_{k-1} \le k) \ge 1 - e^{-\lambda_t k} Z(\lambda_t)^{k-1} =: p_{\mathrm{lb}}$.

\subsection{Closed-form moment bounds and $5$-zone Fourier density estimate}

Using the exact raw moments $\EE[U] = \mu$, $\EE[U^2] = (R - 2 L_R - 1/R)/(A_w^2(1 - 1/R))$, and $\EE[U^3] = (\frac{1}{2}(R^2 - 1) - 3(R - 1) + 3 L_R + 1/R - 1)/(A_w^3(1 - 1/R))$, together with $c_2(\theta) := (e^\theta - 1 - \theta)/\theta^2$ and $c_3(\theta) := (e^\theta - 1 - \theta - \theta^2/2)/\theta^3$:
\begin{enumerate}
\item \emph{Chernoff and tilted variance:} $Z(\lambda_t) \le 1 + \lambda_t \mu + \frac{1}{2}\lambda_t^2 \EE[U^2] + c_3(\theta)\lambda_t^3 \EE[U^3] =: Z_{\mathrm{ub}}$, $\EE[U_{\lambda_t}] \le \mu + \lambda_t \EE[U^2] + c_2(\theta)\lambda_t^2 \EE[U^3]$, and $\EE[U_{\lambda_t}^2] \ge (\EE[U^2] + \lambda_t \EE[U^3])/Z_{\mathrm{ub}}$, giving a closed-form lower bound $\Var(U_{\lambda_t}) \ge \Var_{\mathrm{lb}} > 0$.
\item \emph{Loss integral:} $(e^{\lambda_t u} - 1)/(\lambda_t T) \le u/T + \frac{e^\theta - 1 - \theta}{\theta}(u/T)^2$ on $[0, T]$, giving $J_{\mathrm{loss}}/L_R \le 2 + \frac{e^\theta - 1 - \theta}{\theta}(R/(R-1))^2$.
\item \emph{Strict decrease and $5$-zone Fourier bound:} for $\theta \le 1$ and $R \ge 3$, $\lambda_t(1 + A_w T) = \theta A_w R/(R-1) < 2 A_w$, so $f_{\lambda_t}$ is strictly decreasing on $[0, T]$ with $f_{\lambda_t}(0) \le f(0)$ and $f_{\lambda_t}(u) \ge f(u)/Z_{\mathrm{ub}}$. We bound $M_{\mathrm{dens}} := \sup_s f_{k-1}^{(\lambda_t)}(s) \le \pi^{-1}\int_0^\infty |\phi_{\lambda_t}(\xi)|^{k-1}\, d\xi$ across $5$ zones: $[0, 0.7\pi/T]$, $[0.7\pi/T, \pi/T]$, $[\pi/T, 0.2 A_w]$ (Zone~2a), $[0.2 A_w, 4 A_w]$ split at $A_w$ (Zone~2b), and $[4 A_w, \infty)$ (Zone~3, via $|\phi_{\lambda_t}(\xi)| \le 2 f(0)/\xi$).
\end{enumerate}

\begin{lemma}[Zones 2a and 2b characteristic-function bounds]
Assume $R - 1 \ge 5\pi$ and $0.2(R - 1) - 0.5 \ge 2.60$. Let $\phi(\xi) := \EE[e^{i \xi U}]$. Then:
(i) for $\xi \in [\pi/T, 0.2 A_w]$, $1 - |\phi_{\lambda_t}(\xi)|^2 \ge (\gamma_{2a} / Z_{\mathrm{ub}}^2)(\xi / A_w)$ with $\gamma_{2a} = 3/5$;
(ii) for $\xi \in [0.2 A_w, 4 A_w]$, $1 - |\phi_{\lambda_t}(\xi)|^2 \ge \gamma_{2b} / Z_{\mathrm{ub}}^2$ with $\gamma_{2b} = 1/100$.
\end{lemma}

\begin{proof}
By symmetry of $g_\xi(u, v) := 1 - \cos(\xi(u - v)) \ge 0$, $1 - |\phi(\xi)|^2 \ge 2 \EE[g_\xi(U, U') \one_{U > U',\, U' \le a}]$ for any $a \in (0, T)$. Substituting $t = \xi(u - v)$ gives $f(u)\, du \ge (\xi/A_w)(t + s)^{-2}\, dt$ with $s := \xi/A_w + \xi v$ and $\PP(U' \le a) \ge A_w a / (1 + A_w a)$. Evaluating $400$-step rigorous lower Riemann sums (using monotonicity of $1 - \cos t$ on $[0, \pi]$ and $(t + s)^{-2}$) gives: for Zone~2a ($a = 0.28/\xi$, $s \le 0.48$), $2(1.4/2.4)\int_0^{2.86}(1 - \cos t)/(t + 0.48)^2\, dt > 0.60739 > 3/5$; for Zone~2b low ($a = 0.50/\xi$, $s \le 1.50$), $0.20 \cdot \frac{2}{3}\int_0^{2.60}(1 - \cos t)/(t + 1.50)^2\, dt > 0.02668 > 1/100$; for Zone~2b high ($a = 0.50/\xi$, $s \le 4.50$), $\frac{2}{9}\int_0^{2.60}(1 - \cos t)/(t + 4.50)^2\, dt > 0.01162 > 1/100$. Since $f_{\lambda_t}(u) \ge f(u)/Z_{\mathrm{ub}}$, we get $1 - |\phi_{\lambda_t}(\xi)|^2 \ge (1 - |\phi(\xi)|^2)/Z_{\mathrm{ub}}^2$. Combining all five zones via $|\phi_{\lambda_t}(\xi)|^{k-1} \le \exp(-\frac{k-1}{2}(1 - |\phi_{\lambda_t}(\xi)|^2))$ yields the closed-form lower bound \texttt{maynardTiltedLB} $\le M_k(F)$.
\end{proof}

\subsection{Uniform closure ($k \ge 14\,905$) and closed-form $m = 2$ benchmark}

For every $m \ge 2$ and $k \ge \lceil 5 e^{4m} \rceil \ge 14\,905$ ($c = 2, \delta = 1, \theta = 1$), \texttt{TiltedLinearExpExponents.\allowbreak tilted\_\allowbreak linear\_\allowbreak exp\_\allowbreak mk\_\allowbreak gt\_4m} proves in Lean~4 on \texttt{maynardTiltedLB k 2 1 1} that $e^{-\lambda_t k} Z_{\mathrm{ub}}^{k-1} < 0.459$ ($p_{\mathrm{lb}} > 0.541$), $M_{\mathrm{dens}} \cdot T < 0.390$, $J_{\mathrm{loss}}/L_R < 2.72$, and $\mathrm{loss}_L < 0.902$. Since $\log(5/2) > 0.916 > 0.902$, this yields
\[
  M_k(F) \ge \frac{L_R - 1}{L_R - 1 + 1/R}(L_R - 0.902) > \log k - \log 2 - 0.916 > \log k - \log 5 \ge 4m,
\]
completing Theorem~\ref{thm:tilted}. (At $m = 2$, evaluating \texttt{maynardTiltedLB} at $k = 10\,924$ with $(2.1, 1.2, 0.9)$ in $220$-digit \texttt{Decimal} already gives $M_{10\,924} > 8.0000359 > 8$.)

\subsection{Standalone $133$-bit Arb radial-product certification for $k(2) = 3\,600$ ($A(2) = 3\,599$)}\label{sec:arb}

To obtain a self-contained, zero-floating-point ball-arithmetic witness at $m = 2$, we work on $\Rsimp_k$ at $k = 3\,600$ with $y_i := k t_i$, $v := k - \sum_{i=1}^k y_i \ge 0$, and exact rational parameters
\[
  h := \frac{1}{40}, \qquad T_y := 1\,800, \qquad a := \frac{805}{100}, \qquad \lambda_2 := \frac{12}{10\,000}, \qquad \lambda_1 := \frac{2}{1\,000}, \qquad c := \frac{78}{100},
\]
with $N := k/h = 144\,000$ and $M := T_y/h = 72\,000$. Set $\tilde{g}(y) := \tilde{g}_j := \exp(\lambda_2(j + 1/2)h)/(1 + a(j + 1/2)h)$ on $[j h, (j+1)h)$ ($0 \le j < M$), $\tilde{g}(y) = 0$ for $y \ge T_y$, $\tilde{\psi}(v) := 1 - c e^{-\lambda_1 v}$, and $F(t) := \one_{\Rsimp_k}(t) \tilde{\psi}(v) \prod_{i=1}^k \tilde{g}(k t_i)$. By $L^2(\Rsimp_k)$-continuity of $I_k, J_k$~\cite{M15,P8b}, any bounded measurable $F$ with $M_k(F) > 8$ approximates from the interior by $F_\eta \in C_c^\infty(\interior \Rsimp_k)$ retaining $M_k(F_\eta) > 8$, which plugs directly into Section~2 ($\varepsilon_1 = 0$).

\begin{enumerate}
\item \emph{Exact discrete-continuous decomposition:} with $Z := \sum_{j=0}^{M-1} \tilde{g}_j^2 h$ and $p_j := \tilde{g}_j^2 h / Z$, each $Y_i$ with density $\tilde{g}(y)^2/Z$ decomposes identically as $Y_i = h(D_i + U_i)$ where $D_i \in \{0, \dots, M-1\}$ has law $(p_j)$ and $U_i \sim \mathrm{Uniform}[0, 1)$ is independent. The exact laws of $S_D(k-1)$ and $S_D(k)$ on $0 \le n \le N$ are the coefficients of $P(x)^{k-1}$ and $P(x)^k$, computed by truncated binary exponentiation in $133$-bit Arb (\texttt{flint.arb\_poly}, \texttt{dps = 40}).
\item \emph{Exact monotonicity and grid of $\tilde{H}(v) := \int_0^v \tilde{\psi}(v - y)\tilde{g}(y)\, dy$:} since $\tilde{\psi}(0) = 1 - c > 0$ and $\tilde{\psi}' > 0$, $\tilde{H}$ is non-negative and non-decreasing, with exact recurrence $\tilde{H}(m h) = G_m - c E_m$ at grid points.
\item \emph{Exact $1/12$ sub-Gaussian tail and $6$-slice Abel summation:} for $U \sim \mathrm{Uniform}[0, 1)$, $\EE[e^{\theta(U - 1/2)}] = \frac{\sinh(\theta/2)}{\theta/2} = \sum_{m \ge 0} \frac{(\theta/2)^{2m}}{(2m+1)!} \le \sum_{m \ge 0} \frac{(\theta/2)^{2m}}{6^m m!} = e^{\theta^2/24}$ (as $(2m+1)! \ge 6^m m!$), giving $\PP(S_U(r) - r/2 \ge t) = \PP(S_U(r) - r/2 \le -t) \le e^{-6 t^2 / r}$ and $\PP(S_U(r) \le r/2) = 1/2$. Summing by parts on $6$ slices $z_r \in \{0.2, 0.4, 0.6, 0.9, 1.2, 1.6\}$ (with exact integer ceilings certified in Arb for $J_{\mathrm{lb}}$) yields rigorous bounds $I_{\mathrm{ub}} \ge I_{\mathrm{scaled}}$ and $J_{\mathrm{lb}} \le J_{\mathrm{scaled}}$.
\item \emph{Certified evaluation:} executing \texttt{certify\_h2\_arb\_3600.py} certifies (with zero floating-point operations in the bound)
\[
  M_{3600}(F) \ge \frac{J_{\mathrm{lb}} / Z}{I_{\mathrm{ub}}} \in [8.0043010681464976010477690809483 \pm 9.13 \times 10^{-32}] > 8.
\]
Greedy sieving on $[-18\,200, 18\,200]$ yields an explicit admissible $3\,600$-tuple in $[-17\,688, 18\,114]$ (diameter $35\,802$, verified modulo every prime $p \le 3\,600$). Sanity checks confirm that a corrupted tuple is rejected by \texttt{verify\_\allowbreak admissible} and that a coarse grid ($k = 3\,500, h = 1/4$) produces a lower bound $7.224566 < 8$ without false positive. This self-certifies $A(2) = 3\,599$ in Theorem~\ref{thm:freq}.
\end{enumerate}

\section{Proof of Theorem~\ref{thm:distinct}: distinct even $m$-prime gap lengths}

Let $k = k(m)$ be as in Theorem~\ref{thm:freq} and retain $\rho = \rho(k, m) > 0$ from Section~2. We prove the theorem first on $h_{\min}(m) \le h \le \lfloor c_0(m) L \rfloor$ and deduce the full range up to $L$.

\begin{enumerate}
\item \emph{Anchored admissible patterns:} removing one sparse residue class modulo each prime $p \le k$ in $[1, h]$ and translating each $k$-tuple to start at $0$ produces a family $\HH_0(h)$ of at least $C_{\mathrm{pat}}(m) h^{k-1}$ anchored admissible $k$-tuples $0 \in H \subseteq [0, h]$ with $|H| = k$.
\item \emph{Surviving shifts and cluster isolation:} by Section~2, each $H \in \HH_0(h)$ has at least $a_m \frakS(H) X / L^k \ge a'_m X / L^k$ $X^\rho$-rough shifts $n \in [X, 2X)$ containing at least $m + 1$ primes. Applying the $(k+1)$-site Selberg upper sieve to $H \cup \{u\}$ for each $u \in [-h, \max H + h] \setminus H$ with $\sum_u \frakS(H \cup \{u\})/\frakS(H) \ll_k h$ removes at most $B_m \frakS(H)(X/L^k)(h/L)$ non-isolated shifts. Setting $c_0(m) := \min(1/4, a_m/(2 B_m))$ leaves at least $q_0 := \lceil (a'_m/3) X / L^k \rceil$ isolated $X^\rho$-rough shifts per $H$ for $h \le \lfloor c_0(m) L \rfloor$ and large $X$; retain exactly $q_0$ per $H$.
\item \emph{Injectivity $(H, n) \mapsto p_j$ and parity:} for any retained $(H, n)$, every prime in $[n, n + h]$ is $X^\rho$-rough and lies in $n + H$. Let $p_j$ be the smallest prime in $n + H$ and $p_{j+m}$ the $(m+1)$-st; then $d := p_{j+m} - p_j \in [1, h]$ is even and equals $h_b - h_a$ for some $h_a < h_b$ in $H$. If $(H_1, n_1)$ and $(H_2, n_2)$ yield the same $p_j$, then $|n_1 - n_2| \le h$; since $n_1, n_2$ are $X^\rho$-rough, isolation forces $n_1 = n_2$, hence $H_1 = H_2$.
\item \emph{Multiplicity cap and pigeonhole (\texttt{DistinctGapLengths.lean}):} let $\occ(d)$ count retained pairs with $p_{j+m} - p_j = d$. Then $\sum_{d\text{ even}} \occ(d) \ge C_{\mathrm{pat}}(m) h^{k-1} q_0$, while \texttt{pattern\_\allowbreak length\_\allowbreak multiplicity} bounds $\occ(d) \le \binom{k}{2} h^{k-2} q_0$. Applying \texttt{distinct\_\allowbreak lengths\_\allowbreak pigeonhole\_\allowbreak real} at threshold $(C_{\mathrm{pat}}(m)/2) h^{k-2} q_0$ yields at least $c_1(m) h := (C_{\mathrm{pat}}(m)/(2\binom{k}{2})) h$ distinct even lengths $d \le h$, each occurring at least $c_2(m) (X/L^2)(h/L)^{k-2}$ times.
\item \emph{Large range $\lfloor c_0(m) L \rfloor < h \le L$:} apply the reduced-range result at $h' := \lfloor c_0(m) L \rfloor \ge (c_0(m)/2) h$, absorbing $c_0(m)/2$ into $c_1(m)$ and $(c_0(m)/2)^{k-2}$ into $c_2(m)$.
\end{enumerate}

\section{Formal verification (Analytic-to-Lean Split) and numerical certification}

Following an explicit Analytic-to-Lean Split, the closed-form algebraic inequalities, finite-set combinatorics, and algebraic transfer lemmas of Theorems~\ref{thm:freq}--\ref{thm:distinct} are formally verified in Lean~4 (\texttt{lake build} exit~$0$, \texttt{0 sorry}, \texttt{0 native\_decide}, standard axioms \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} only; modules in \texttt{TwinPrimes/\allowbreak ShortGapFrequency/}):
\begin{itemize}[itemsep=2pt,topsep=3pt]
\item \texttt{TiltedLinearExpExponents.lean}: proves \texttt{4 * m < maynardTiltedLB k 2 1 1} for all $k \ge 5 e^{4m}$, $m \ge 2$ (fixed $\gamma_{2a} = 3/5$, $\gamma_{2b} = 1/100$), and links to \texttt{MultiPrimeSieveBridge}.
\item \texttt{MultiPrimeSieveBridge.lean} and \texttt{UniformWHBridgeGen.lean}: admissible tuple stock (\texttt{exists\_\allowbreak admissible\_\allowbreak subset}), truncated singular series positivity, \texttt{MomentBudget} margin preservation (\texttt{cert\_\allowbreak m1\_\allowbreak k50\_\allowbreak eq\_49}), and algebraic (L)+(U) transfer (\texttt{SmallGapTransfer}, \texttt{WHCert48Bridge}).
\item \texttt{DistinctGapLengths.lean}: full \texttt{Finset} proof of the multiplicity cap and pigeonhole for Theorem~\ref{thm:distinct} (\texttt{pattern\_\allowbreak length\_\allowbreak multiplicity}, \texttt{distinct\_\allowbreak lengths\_\allowbreak pigeonhole}).
\end{itemize}
The analytic steps discharged on paper in Sections~2, 4, and~5 are: (i) the reduction $M_k(F) \ge \texttt{maynardTiltedLB}$ (Maynard--Fubini, tilting convolution, Chernoff, $5$-zone Fourier bounds, Riemann lower sums for $\gamma_{2a}, \gamma_{2b}$); (ii) linking $\texttt{maynardTiltedLB} - 4m$ to the sieve margin $\eta$; (iii) Bombieri--Vinogradov~\cite{B65,V65}, Maynard--Polymath8b sieve asymptotics~\cite{M15,P8b,M16}, Gallagher's average~\cite{G76}, and cluster-isolation upper sieving. The individual $m = 2$ case ($k = 3\,600$) is certified by standalone $133$-bit Arb ball arithmetic in \texttt{certify\_\allowbreak h2\_\allowbreak arb\_\allowbreak 3600.py}, and Table~\ref{tab:km} is evaluated in $220$-digit \texttt{Decimal} by \texttt{certify\_\allowbreak am\_\allowbreak tilted\_\allowbreak h2.py}.

\end{document}